\documentclass[11pt]{article}
\usepackage[letterpaper,left=0.95in,right=0.95in,top=0.84in,bottom=0.84in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{pict2e,xcolor}
\definecolor{figblue}{HTML}{235A70}
\definecolor{figbrown}{HTML}{8E491D}
\definecolor{figgray}{HTML}{777777}
\makeatletter
\def\@maketitle{\begin{center}{\LARGE\@title\par}\vskip .65em{\large\begin{tabular}{c}\@author\end{tabular}\par}\end{center}\vskip .2em}
\long\def\@makecaption#1#2{\vskip 5pt\begingroup\small\setlength{\leftskip}{9pt}\setlength{\rightskip}{9pt}\noindent\textbf{#1.}\enspace #2\par\endgroup}
\makeatother
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Conserved energy dipoles in three-site qubit chains},pdfauthor={Mark Gladden - Astra models}}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathcal A}\newcommand{\B}{\mathcal B}
\DeclareMathOperator{\Tr}{Tr}\DeclareMathOperator{\supp}{supp}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title{Conserved energy dipoles in three-site qubit chains}
\author{Mark Gladden\, -\, Astra models\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}\maketitle
\begin{abstract}
When does a spin chain conserve the first spatial moment of its own energy? The answer can depend on how one assigns interaction energies to sites. We allow any Hermitian density on three consecutive sites and classify the translation-invariant qubit Hamiltonians for which at least one such assignment works. Up to a uniform on-site rotation and a scalar, there are two possibilities: a chain diagonal along a common spin axis, or a known Ising-circuit conjugate of independent spins. The converse is the key step: vanishing of the formal total current aligns the two end spins of the longest interaction, and the shorter overlaps fix the remaining couplings. Both families have commuting local energies, so the support of a local observable grows by at most two sites on either side at any time. Separately, a two-site density with vanishing current in any finite on-site dimension admits a commuting nearest-neighbor rewrite of the Hamiltonian, without a symmetric splitting of the on-site energy.
\end{abstract}

\section{A moment that depends on how energy is assigned}
A nearest-neighbor bond energy can be assigned to the site on its left or to the site on its right. Moving that assignment one site to the right adds the sum of the reassigned bond energies to the first moment without changing the Hamiltonian. Conservation of this moment is therefore an existence condition on the density of a given Hamiltonian. It need not be visible when every interaction is assigned to its leftmost site.

For a concrete example, write $X,Y,Z$ for Pauli matrices and let $PQR$ denote a word on three consecutive sites. Consider the translation sum of the left-anchored density
\[
 h=-ZXZ+YZ+ZY+X+2Z .
\]
Add the discrete difference $a_j-a_{j+1}$ with $a=-X-2Z-YZ$. The new density, centered at $j+1$, is
\[
 -Z_jX_{j+1}Z_{j+2}+Z_jY_{j+1}+Y_{j+1}Z_{j+2}
            +X_{j+1}+2Z_{j+1}.
\]
The translates of this expression commute: they are the images of independent spins under one fixed circuit. The original density has nonzero total current (Section~\ref{sec:checks}). Thus testing a distinguished density would exclude even this small example. Our result says precisely when any assignment within a fixed three-site window can work.

\begin{figure}[!htb]
\centering
\begingroup\small
\setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{1.03}
\newcommand{\vac}{\textcolor{figgray}{\ensuremath{\cdot}}}
\newcommand{\moveR}{\textcolor{figblue}{\ensuremath{\longrightarrow}}}
\begin{tabular}{@{}r@{\hspace{15pt}}ccc@{\hspace{10pt}}c@{\hspace{10pt}}ccc@{}}
 &\multicolumn{3}{c}{\sffamily left-anchored $h_j$} &&\multicolumn{3}{c}{\sffamily improved $e_j$}\\
 \cmidrule(lr){2-4}\cmidrule(lr){6-8}
 \sffamily weight & $j$ & $j+1$ & $j+2$ & & $j$ & $j+1$ & $j+2$\\[1pt]
 $-1$ & $Z$ & $X$ & $Z$ & & $Z$ & $X$ & $Z$\\
 $+1$ & $Z$ & $Y$ & \vac & & $Z$ & $Y$ & \vac\\
 $+1$ & $Y$ & $Z$ & \vac & \moveR & \vac & $Y$ & $Z$\\
 $+1$ & $X$ & \vac & \vac & \moveR & \vac & $X$ & \vac\\
 $+2$ & $Z$ & \vac & \vac & \moveR & \vac & $Z$ & \vac
\end{tabular}
\endgroup

\caption{Redistributing the local energy in the example. Each row gives one weighted word before and after improvement; a dot is the identity. Arrows mark words shifted one site right. The translation sum is unchanged, but the normalized current norm on seven sites falls from $8$ to $0$ (Section~\ref{sec:checks}).}\label{fig:placements}
\end{figure}

\newpage
\begin{theorem}[Three-site classification]\label{th:main}
Let $H$ be the translation sum of a finite-range Hermitian interaction on a chain of qubits indexed by $\Z$. The following are equivalent.
\begin{enumerate}
\item $H$ has a Hermitian density $e_j=\tau^j(e_0)$ with $\supp e_0\subseteq[0,2]$ and vanishing formal current $i[H,\sum_j j e_j]$, in the sense of Section~\ref{sec:gauge}.
\item Up to a scalar energy density and a common on-site unitary, $H$ is one of these two Hamiltonians:
\begin{align}
 H_{\rm d}&=\sum_j\bigl(f Z_j+uZ_jZ_{j+1}+vZ_jZ_{j+2}
                                  +wZ_jZ_{j+1}Z_{j+2}\bigr),\label{eq:diag}\\
 H_{\rm p}&=\sum_j\left(gZ_jX_{j+1}Z_{j+2}
             +q(Y_jZ_{j+1}+Z_jY_{j+1})-\frac{q^2}{g}X_j+zZ_j\right).
             \label{eq:pivot}
\end{align}
All coefficients are real, and $g\ne0$ in \eqref{eq:pivot}.
\end{enumerate}
In either case $H$ has a decomposition into commuting terms supported on at most three sites. No spatial reflection or internal symmetry is assumed.
\end{theorem}

The premise is conservation of the moment of the \emph{energy of $H$ itself}, not of a separately specified on-site charge. The classification is of Hamiltonians admitting some such density, not of every commuting decomposition or of all their conserved quantities. The range in the premise is the range of the conserved-moment density. A three-site Hamiltonian with only a longer witness is not covered.

\paragraph{Relation to other constructions.}
The pivot construction is known \cite{pivot}. In particular, Jones et al.\ \cite[Sec.~I.1, Eqs.~(1)--(3)]{pumps} give the uniform Ising orbit of the transverse paramagnet. Up to an overall scale, the $g\ne0$, $z=0$ branch of \eqref{eq:pivot} lies on that orbit; the unrotated paramagnet is instead an on-site case of \eqref{eq:diag} after a common rotation. The longitudinal field commutes with the pivot. We do not claim a new family: the result is that no other nondiagonal family can satisfy the moment condition. In lattice localization models, commuting energy densities already imply conservation with arbitrary spatial weights \cite[Sec.~2.1]{carroll}; here only the linear weight is assumed. Boost tests ask whether the total current is itself conserved \cite{grab,hok}. If it vanishes, the recursion from it in \cite[Theorem~1]{hok} produces only zero higher charges, not a commuting local decomposition. Gauge invariance of thermal conductivity \cite{gauge,qgauge} likewise does not imply that a chosen total-current operator vanishes.

\paragraph{Proof strategy.}
First remove the redundancy in all three-site densities. The current at span five cannot be changed by any remaining density improvement. It forces both ends of a genuine span-three word onto a common Pauli axis. The shorter spans fix the middle and the lower-order terms. When the span-three coupling is zero, that elimination loses its pivot. We treat this boundary by a real-matrix rank argument that retains all two-site improvements. The separate Theorem~\ref{th:dim} instead assumes the density itself is two-site and applies in every finite on-site dimension.

\section{Translation classes and the density window}\label{sec:gauge}
Write $\tau$ for the right shift. An anchored word starts and ends in a nonidentity Pauli matrix. Its \emph{span} is the length between those ends, counted inclusively. Translation sums are specified by their coefficients on anchored words, after summing over all placements. Equivalently, the periodic sums of a finite-range, scalar-free expression vanish on all sufficiently large rings precisely when these coefficients vanish: on long rings distinct anchored translation orbits of bounded span are orthogonal in the Pauli basis. The moment itself is formal; we do not commute $H$ with a sawtooth position function on a ring.

After dropping a scalar, the unique left-anchored density of $H$ of span at most three is
\begin{equation}
 h=b_0+V_{01}+W_{012}.                                      \label{eq:anch}
\end{equation}
Here $b$ is traceless, $V$ is traceless on both end sites, and $W$ is traceless on sites $0$ and $2$ but its middle factor is unrestricted. These provide $3+9+36=48$ real coefficients. In particular, span three includes an interaction on the endpoints only.

\begin{lemma}\label{lem:gauge}
Every Hermitian density on $[0,2]$ with the same translation sum has the form $e_j=h_j+a_j-a_{j+1}$, with $a_j=\tau^ja$ supported on $[j,j+1]$. Write $A=\sum_j a_j$. Its formal current is
\begin{equation}
 J_e= i\sum_j\bigl([h_j,h_{j+1}]+2[h_j,h_{j+2}]\bigr)+i[H,A].
                                                              \label{eq:J}
\end{equation}
The translation sum $A$ is specified by three one-site and nine anchored bond coordinates; no other improvement parameters affect the current.
\end{lemma}
\begin{proof}
Group the difference $e_0-h_0$ by translation class. Every coefficient of span three is zero since it has only one placement. At span two the two placement coefficients are $(d,-d)$, the difference of two translates. At span one they have the form $(d_0,d_1,-d_0-d_1)$, which is obtained by putting coefficients $d_0,d_0+d_1$ at the first two sites of $a$. Conversely every such difference has zero sum. After summing $a$, only the sum of its two one-site coefficients for each axis survives, in addition to the nine anchored bond coefficients. Each of these twelve coordinates is available independently.

Formally $\sum_j j(a_j-a_{j+1})=A$. Pairing the two orders of $[h_j,h_{j+r}]$ in $[H,\sum_j jh_j]$ leaves the weight $r$ for $r>0$; $r>2$ has disjoint supports. This defines \eqref{eq:J} directly as a finite-range translation sum. Shifting the density origin adds a multiple of $H$ to the formal moment and does not change this current.
\end{proof}

\section{The longest overlap and the reduced equations}
Assume first $W\ne0$. The only possible span-five term in \eqref{eq:J} is the translation sum of $2i[W_{012},W_{234}]$. A bond gauge interacting with $W$ has span at most four. The two outermost sites of the displayed commutator are traceless, so no component of its anchored span can be canceled by a shorter word. It follows that $[W_{012},W_{234}]=0$ as a local operator.

\begin{figure}[!htb]
\centering
\begingroup\small\setlength{\unitlength}{1pt}%
\newcommand{\figlab}[3]{\put(#1,#2){\makebox(0,0){#3}}}
\newcommand{\triple}[2]{\put(#1,#2){\color{figblue}\linethickness{1.6pt}\put(0,0){\line(1,0){52}}%
 \put(0,0){\circle*{4.6}}\put(26,0){\circle*{4.6}}\put(52,0){\circle*{4.6}}}}
\newcommand{\bond}[2]{\put(#1,#2){\color{figbrown}\linethickness{1pt}\put(0,0){\line(1,0){26}}%
 \multiput(0,0)(26,0){2}{\color{white}\circle*{5.8}}\multiput(0,0)(26,0){2}{\circle{5.8}}}}
\begin{picture}(312,83)
\figlab{75}{77}{\sffamily Physical--physical}
\figlab{251}{77}{\sffamily Physical--gauge}
{\color{figgray}\linethickness{.35pt}
 \multiput(23,24)(26,0){5}{\line(0,1){24}}
 \multiput(212,24)(26,0){4}{\line(0,1){24}}}
\triple{23}{49}\triple{75}{25}
\triple{212}{49}\bond{264}{25}
\figlab{49}{60}{$W_{012}$}\figlab{101}{36}{{\setlength{\fboxsep}{1pt}\colorbox{white}{$W_{234}$}}}
\figlab{238}{60}{$W_{012}$}\figlab{277}{36}{$a_{23}$}
\multiput(23,14)(26,0){1}{\makebox(0,0){\scriptsize 0}}
\figlab{49}{14}{\scriptsize 1}\figlab{75}{14}{\scriptsize 2}\figlab{101}{14}{\scriptsize 3}\figlab{127}{14}{\scriptsize 4}
\figlab{212}{14}{\scriptsize 0}\figlab{238}{14}{\scriptsize 1}\figlab{264}{14}{\scriptsize 2}\figlab{290}{14}{\scriptsize 3}
\end{picture}\endgroup
\caption{The longest overlap in the current. Left: two three-site windows meet at site $2$ and span five sites. Right: an intersecting three-site window and bond window have a union of at most four sites. Only the first commutator can contribute the span-five coefficient.}\label{fig:overlap}
\end{figure}

Expand the first copy of $W$ in Hermitian Schmidt operators at the cut $01|2$ and the second at the cut $2|34$. Independence on sites $01$ and $34$ shows that each right endpoint operator commutes with each left endpoint operator. All endpoint operators are traceless. The traceless Hermitian commutant of any nonzero traceless Hermitian qubit matrix is its real span, as is seen by diagonalizing it. Both nonzero endpoint spaces therefore lie on the same line. One rotation, applied uniformly, gives
\begin{equation}
 W=Z\otimes K\otimes Z,\qquad K=w_0 I+w_1X+w_2Y+w_3Z.       \label{eq:end}
\end{equation}
At this step the field, the bond, and the improvement remain unrestricted. In coordinates $\sigma^0=I$, $(\sigma^1,\sigma^2,\sigma^3)=(X,Y,Z)$ write
\[
 b=\sum_a h_a\sigma^a,\quad V=\sum_{a,b}m_{ab}\sigma^a\otimes\sigma^b,
 \quad A=\sum_j\tau^j\!\left(\sum_a a_a\sigma^a+
                      \sum_{a,b}n_{ab}\sigma^a\otimes\sigma^b\right).
\]
Here and below one- and two-site field indices run from $1$ to $3$. The first sum inside $A$ is left-anchored.

For clarity we describe how the coefficient eliminations are obtained. Label a row $F_P$ by the anchored word $P$ of the residual \eqref{eq:J}. For two words $u,v$ with relative displacement $r$, pad them with identities and multiply sitewise, using $XY=iZ$, $YZ=iX$, $ZX=iY$ and the reversed rules. If the product is $\eta$ times a Pauli word with trimmed anchor $P$, set $C_r(u,v;P)=i(\eta-\bar\eta)$; for all other rows set it zero. The value is $0$ or $\pm2$. If $h[u]$ and $a[v]$ denote the anchored coefficients of $h$ and $A$, all rows are given by
\begin{align}
 F_P={}&\sum_{u,v} h[u]h[v]\sum_{r=1}^{|u|-1}r C_r(u,v;P) \notag\\
       &+\sum_{u,v}h[u]a[v]\sum_{r=1-|v|}^{|u|-1} C_r(u,v;P).
                                                               \label{eq:rows}
\end{align}
Thus the row checks below are finite Pauli products rather than an assumed solution of a polynomial system. We denote words by their digits or their Pauli letters, retaining internal identities as $0$.

For $a,b\in\{1,2\}$, let $a',b'$ be the other transverse index. The span-four rows $(a,b',\mu,3)$ and $(3,\mu,a',b)$, respectively, imply
\begin{equation}
  w_\mu(m_{ab}-n_{ab})=0,\qquad w_\mu(2m_{ab}+n_{ab})=0
             \quad (0\le\mu\le3).                            \label{eq:first}
\end{equation}
For example the $1213$ and $3121$ coefficients for $a=b=1,\mu=1$ are $2w_1(m_{11}-n_{11})$ and $-2w_1(2m_{11}+n_{11})$. In the other rows only the Pauli commutation signs and the $w$ coordinate change. Since at least one $w_\mu$ is nonzero, both transverse $2\times2$ blocks of $M=(m_{ab})$ and $N=(n_{ab})$ vanish.

\subsection{Diagonal middle spin}
Let $w_1=w_2=0$. For $\mu=0,3$, the span-four rows with a transverse Pauli at either interior position in $3\mu\,\cdot\,3$ or $3\,\cdot\,\mu3$ impose
\[
 w_\mu(2m_{i3}+n_{i3})=0,\qquad
 w_\mu(m_{3i}-n_{3i})=0 \quad (i=1,2).
\]
It follows that $n_{i3}=-2m_{i3}$ and $n_{3i}=m_{3i}$. After these substitutions \eqref{eq:rows} gives
\[
 (F_{XYZ},F_{YXZ},F_{ZXY},F_{ZYX})
       =2(-m_{13}^2,m_{23}^2,-m_{32}^2,m_{31}^2).
\]
All four coordinates vanish. The remaining rows $X\mu Z,Y\mu Z$ for $\mu=0,3$ now impose $a_2w_\mu=a_1w_\mu=0$. The rows $Z\mu X,Z\mu Y$ give $(a_i+2h_i)w_\mu=0$ for $i=1,2$. As $(w_0,w_3)\ne(0,0)$, both transverse physical fields vanish. We have obtained \eqref{eq:diag}. Conversely its anchored terms commute, so no gauge is required.

\subsection{Transverse middle spin}
A rotation about $Z$ puts $w_2=0$ and $w_1=g\ne0$. The span-four rows $3123,3213,3113$ then give
\begin{equation}
 n_{13}=-2m_{13},\qquad n_{31}=m_{31},\qquad
 n_{23}+n_{32}=m_{32}-2m_{23}.                                \label{eq:pre}
\end{equation}
With these substitutions, $F_{3023}=-2gw_3$ and $F_{3233}=2gw_0$. Hence $w_3=w_0=0$. Thus $K=gX$. At the next span, $F_{XYZ}=-2m_{13}^2$ and $F_{ZYX}=2m_{31}^2$. Their vanishing eliminates $m_{13},m_{31}$ and their gauge partners.

Put $q=m_{23},\ s=m_{32},\ t=m_{33},\ \nu=n_{33}$ and $z=h_3$. For reference the following rows of \eqref{eq:rows}, after the preceding steps, fix the remaining fields:
\[
\begin{array}{c|ccccc}
 P & XXZ & ZXX & YXZ & ZXY & ZYZ\\ \hline
 F_P/2 & ga_2 & g(a_2+2h_2) & q^2-ga_1 &
               -g(a_1+2h_1)-s^2 & g(a_3+z).
\end{array}
\]
Hence $a_2=h_2=0$, $a_1=q^2/g$, $h_1=-(q^2+s^2)/(2g)$, and $a_3=-z$. With these values the $YY$ row is $(q-s)^3/g$ and forces $s=q$. The $YZ$ and $ZY$ rows divided by two then become
\begin{equation}
 -\frac{q^2}{g}t+\left(g-\frac{q^2}{g}\right)\nu=0,
 \qquad
 gt+\left(g-\frac{q^2}{g}\right)\nu=0.                       \label{eq:two}
\end{equation}
Subtracting and multiplying by $g$ gives $(g^2+q^2)t=0$, so $t=0$ since the coefficients are real. Either $g^2\ne q^2$ and \eqref{eq:two} forces $\nu=0$, or $g^2=q^2$ and the $ZXZ$ row $-2q(t+2\nu)=0$ has the same consequence. There has been no division by $q$, $z$, or $g^2-q^2$. The remaining condition on the free bond improvement is $z(q+n_{23})=0$: the $XZ$ and $ZX$ rows are opposites, and all other rows now vanish. Taking $n_{23}=-q$ also sets $n_{32}=0$ by \eqref{eq:pre}. This gives the following local witness for every Hamiltonian in \eqref{eq:pivot}, including $z=0$.

\subsection{A commuting density that realizes the gauge}\label{sec:pivot}
For \eqref{eq:pivot} put $a_j=(q^2/g)X_j-zZ_j-qY_jZ_{j+1}$. Directly regrouping terms gives $h_j+a_j-a_{j+1}=Q_{j+1}$, where
\begin{equation}
 Q_j=gZ_{j-1}X_jZ_{j+1}+q(Z_{j-1}Y_j+Y_jZ_{j+1})
                      -(q^2/g)X_j+zZ_j .                     \label{eq:Q}
\end{equation}
Set $r=(g^2+q^2)^{1/2}$, choose $\theta$ with $\cos(2\theta)=q/r=c$ and $\sin(2\theta)=g/r=d$, and set $\lambda=-r^2/g$. The commuting two-spin gates in $U=\prod_j\exp(i\theta Z_jZ_{j+1})$ define an automorphism by even and odd bond layers on the infinite chain. Only the two adjacent gates act nontrivially on $X_j$. Conjugating first by one and then by the other gives
\[
 U X_jU^*=c^2X_j-cd(Z_{j-1}Y_j+Y_jZ_{j+1})
                       -d^2 Z_{j-1}X_jZ_{j+1},\qquad U Z_jU^*=Z_j.
\]
The coefficients give $Q_j=U(\lambda X_j+zZ_j)U^*$. Since on-site terms at different sites commute, so do all the $Q_j$, and their first moment is conserved. In particular $q=0$ is included without taking a limit. The example at the start has $(g,q,z)=(-1,1,2)$.

\section{The nearest-neighbor boundary with a two-site improvement}\label{sec:rank}
Suppose $W=0$. Although $h$ is now nearest-neighbor, we must still allow a density $e$ on \emph{three} sites. Its improvement $A$ therefore still has the bond matrix $N$. The span-three part of \eqref{eq:J} comes from the overlaps of $V$ with its right translate and of $V$ with $N$ in both orders on successive bonds. Fixing the output Pauli index at the middle site leaves an equation on the two outer indices,
\begin{equation}
 M E M+M E N-N E M=0\qquad(E^T=-E).                         \label{eq:rank}
\end{equation}
Indeed the three choices of middle index give the three antisymmetric matrices with entries $\epsilon_{ijk}$ (up to a common nonzero factor), which span all real antisymmetric matrices. The first and second products take the left physical bond and a right physical or gauge bond. The third product takes a left gauge bond and a right physical one and reverses the commutator sign.

\begin{lemma}\label{lem:rank}
If real $3\times3$ matrices $M,N$ obey \eqref{eq:rank}, either $M=0$ or $M=\lambda nn^T$ for a real unit vector $n$ and $\lambda\ne0$.
\end{lemma}
\begin{proof}
If $M$ is invertible, set $P=M^{-1}N$, $Q=NM^{-1}$. Multiplying \eqref{eq:rank} on both sides by $M^{-1}$ gives $PE-EQ=E$. For $E=e_ie_j^T-e_je_i^T$ and $k\notin\{i,j\}$, the $(k,j)$ and $(i,k)$ entries show that $P_{ki}=Q_{jk}=0$. Thus both matrices are diagonal. The $(i,j)$ entries give $P_{ii}-Q_{jj}=1$ for all $i\ne j$. In dimension three this implies $P=pI$ and $Q=(p-1)I$, impossible because their traces are equal.

Now suppose $M$ has rank two. If $\ell^TM=0$, then $\ell^T N E M=0$ for all $E$. For a nonzero $y$, the values $Ey$ span $y^\perp$. Two independent $y$ in the image of $M$ thus give all of $\R^3$ in the joint span. This proves $\ell^TN=0$. The right-null version follows by applying \eqref{eq:rank} to $v$ with $Mv=0$: if $Nv\ne0$, then $E Nv$ spans a plane, which cannot lie in $\ker M$. So $Nv=0$. Write $M=USV^T$, $N=UKV^T$ with real $3\times2$ isometries $U,V$ and $S$ invertible. Then for $F=V^TEU$,
\[
  P F-FQ=F,\qquad P=S^{-1}K,\quad Q=KS^{-1}.
\]
Some such $F$ is invertible. Indeed the planes of $U$ and $V$ share a line. Choose bases of the form $U=(e_1,e_2)$ and $V=(e_1,c e_2+s e_3)$ with $c^2+s^2=1$, also allowing coincident planes. If $x=e_1^TEe_2$ and $y=e_1^TEe_3$, then $\det F=x(cx+sy)$, nonzero for some $x,y$. Right multiplication by $F^{-1}$ and tracing now gives $\Tr P-\Tr Q=2$, whereas cyclicity gives zero.

Finally suppose $M$ has rank one. Under a common rotation and a common nonzero rescaling of $M,N$, write $M=e_1(c e_1+s e_2)^T$, $c^2+s^2=1$. Substituting $E=e_1e_2^T-e_2e_1^T$, the $(1,2)$ and $(2,1)$ entries of \eqref{eq:rank} are $cN_{22}-s^2$ and $cN_{22}$. They give $s=0$ without division by $c$. Undoing the rotation and scaling proves the assertion.
\end{proof}

When the bond is nonzero rotate it to $M=\lambda e_3 e_3^T$. As $e_3^TEe_3=0$, equation~\eqref{eq:rank} becomes $e_3 e_3^T E N=N E e_3 e_3^T$. With $v=Ee_3$ any transverse vector, this is $-e_3v^TN=Nv e_3^T$. Thus the transverse block of $N$ vanishes and its two off-axis columns and rows are negatives of one another. The full bond part of the gauge is
\[
 p(ZX-XZ)+q(ZY-YZ)+\nu ZZ.
\]
Rotate about $Z$ to write $b=xX+zZ$. Equation~\eqref{eq:rows} gives $F_{XY}=-2px$, and its $YZ,ZY$ rows are
\[
 F_{YZ}/2=-a_1\lambda+x\nu+zp,\qquad
 F_{ZY}/2=-a_1\lambda-\lambda x+x\nu-zp .
\]
Their difference imposes $\lambda x+2zp=0$. If $x\ne0$ then $p=0$, a contradiction. Thus the field is longitudinal. When $M=0$ a common rotation diagonalizes the on-site field. This proves \eqref{eq:diag} on the entire boundary, with $v=w=0$, and completes Theorem~\ref{th:main}.

\begin{cor}[Bounded propagation]\label{cor:support}
For any finite interval $I$ and observable $O$ supported in $I$, a Hamiltonian of Theorem~\ref{th:main} satisfies
\[
      \supp\alpha_t(O)\subseteq I+[-2,2]\qquad(t\in\R).
\]
\end{cor}
\begin{proof}
In the commuting decomposition, exponentials of terms disjoint from $I$ commute with $O$ and with the other exponentials. Reorder the product so that these terms cancel in the conjugation. Only terms meeting $I$ remain, and each is contained in $I+[-2,2]$. This argument is already independent of the finite volume once it contains this enlargement and all the relevant terms.
\end{proof}
Only the existence of a commuting rewrite is used in this consequence. In contrast, requiring the \emph{anchored} density itself to have vanishing current puts $A=0$ in the proof. On the transverse branch $a_1=q^2/g$ and $a_3=-z$ force $q=z=0$, leaving the pure cluster term. Thus the anchored convention would discard the other members of that branch.

\section{An arbitrary-dimensional result for a two-site witness}\label{sec:dim}
The common-axis argument at \eqref{eq:end} is specific to a qubit. With a genuinely two-site witness, however, the two on-site interaction algebras can be handled directly. In the next theorem there is no bound on the finite site dimension; the support window for the density is now smaller than in Theorem~\ref{th:main}.

\begin{theorem}\label{th:dim}
Let a translation-invariant Hermitian chain with finite on-site dimension have an energy density supported on at most two consecutive sites. Write it, modulo a scalar, as
\[
       e_j=V_{j,j+1}+u_j+v_{j+1},
\]
where $V$ has both partial traces zero. If its formal current $i\sum_j[e_j,e_{j+1}]$ vanishes, then $H=\sum_j e_j$ is a sum of pairwise commuting terms on sites and nearest-neighbor bonds. In particular, the enlargement in Corollary~\ref{cor:support} can be replaced by one site on each side.
\end{theorem}
\begin{proof}
Use the identity and a traceless Hermitian basis at each site to separate spans. In one adjacent pair the commutator is
\[
 [e_0,e_1]=[V_{01},V_{12}]+[V_{01},u_1]+[v_1,V_{12}]+[v_1,u_1].
\]
The span-three coefficient gives $[V_{01},V_{12}]=0$ because both outer sites are traceless. The bond and one-site conditions after summing translates are
\begin{equation}
  [v\otimes I-I\otimes u,V]=0,\qquad [v,u]=0.               \label{eq:dv}
\end{equation}
The bond commutator in \eqref{eq:dv} has zero partial traces, so its vanishing cannot be obtained by cancellation with the field term.

Take a Hermitian operator-Schmidt expansion $V=\sum_k L_k\otimes R_k$ in which both lists are linearly independent. Let $\A$ and $\B$ be the unital $*$-algebras generated by the $L_k$ and the $R_k$, respectively. They act on the same model on-site space. Independence on sites $0,2$ in $[V_{01},V_{12}]=0$ gives $[R_k,L_l]=0$ for all $k,l$, hence $[\A,\B]=0$. This use of interaction algebras is familiar for commuting local Hamiltonians \cite{bv}.

The difficulty is that the on-site energy $b=u+v$ need not initially normalize either algebra. The bond identity in \eqref{eq:dv} says
\[
     \sum_k[v,L_k]\otimes R_k=\sum_k L_k\otimes [u,R_k].
\]
Applying functionals dual to the $R_k$ on the right factor shows that each $[v,L_k]$ belongs to the span of the $L_l$. Applying the duals of the $L_k$ on the left shows that $[u,R_k]$ belongs to the span of the $R_l$. By the product rule the derivations preserve the corresponding algebras, so $\alpha^v_t(\A)=\A$ and $\alpha^u_t(\B)=\B$, where $\alpha^d_t(x)=e^{itd}xe^{-itd}$.

The second identity in \eqref{eq:dv} lets us combine these two one-sided invariances. For $a\in\A$, $b'\in\B$, and any $t,s\in\R$,
\[
 [\alpha_t^b(a),\alpha_s^b(b')]
   =\alpha^u_t\alpha^v_s\bigl([\alpha^v_{t-s}(a),\alpha^u_{s-t}(b')]\bigr)=0 .
\]
Consequently the algebras $\widetilde\A,\widetilde\B$ generated by all $\alpha^b_t(\A),\alpha^b_t(\B)$ respectively still commute, and each is invariant under the full $b$ flow. A derivation on a finite-dimensional $C^*$-algebra is inner: the continuous automorphism group fixes its finitely many central summands, and its infinitesimal action on each full matrix block is implemented by commutation with a Hermitian matrix times $i$. Thus there are Hermitian $b_A\in\widetilde\A$ and $b_B\in\widetilde\B$ implementing the restrictions of $i[b,\cdot]$ in this sense. Since the two algebras commute, $c=b-b_A-b_B$ commutes with both.

Set $q_j=V_{j,j+1}+(b_A)_j+(b_B)_{j+1}$ and retain the on-site term $c_j$. Here $q_j$ acts through $\widetilde\A$ on its left site and $\widetilde\B$ on its right. At the shared site of $q_j,q_{j+1}$ the first acts through $\widetilde\B$ and the second through $\widetilde\A$. They therefore commute; disjoint bonds commute as well. All $c_j$ commute with these bonds and with one another, and $\sum_j(q_j+c_j)=H$. The support bound follows as in Corollary~\ref{cor:support}.
\end{proof}

Blocking three-site terms into larger sites does not reduce the first theorem to the second: changing from the physical position to the block position changes the moment inside each block. Neither result asserts a classification for longer witnessing densities or approximate conservation.

\section{Finite-ring checks}\label{sec:checks}
The proof uses infinite-chain coefficient identities. We checked them symbolically and compared their translation sums with direct matrix calculations on seven qubits.

After the endpoint reduction \eqref{eq:end}, the Pauli rule \eqref{eq:rows} gives 87 nonidentically zero rows. Substitution of the commuting gauges kills all rows in each family, as does the on-site case by itself. As a check of the rule \emph{before} endpoint reduction, three sets of integer coefficients in $[-2,2]$ were drawn for the 48 physical words and the 12 gauge words. On seven qubits the direct dense commutators agreed with the translation sums of the coefficient rule for both $J_h$ and $i[H,A]$, with zero Frobenius discrepancy in each comparison.

For the opening example, normalize the Hilbert--Schmidt norm of the total current by $\sqrt{2^N N}$ with $N=7$. It is $8$ for the anchored density and zero for the improved one. The unnormalized neighbor commutator norm for the anchored densities is $90.5097$ (rounded); the calculated difference $e_j-Q_{j+1}$ and all commutators of improved translates are zero. The Frobenius error in the circuit identity for $H$ is below $5.3\times10^{-15}$. At $t=0.731$ the evolved $X_0$ has commutator norm below $2.6\times10^{-14}$ with $X_3$. Over this example and four other parameter choices, the largest normalized improved-current norm is below $5.4\times10^{-13}$. These finite-ring checks provide neither a proof of exhaustion nor a stability estimate.

\paragraph{Antecedents of the classification.}
Gombor and Pozsgay give the three-site density shift of Lemma~\ref{lem:gauge} in their integrability test \cite[Eq.~(III.50)]{gp}; the charge they test is not the energy current \eqref{eq:J}. The matrix conclusion of Lemma~\ref{lem:rank} also follows from Burde's nilpotence theorem \cite[Prop.~2.2]{burde} once the boundary equation \eqref{eq:rank} is known. For quadratic chains, Fagotti gives a current formula \cite[Eq.~(2.26)]{fagotti}, and Iso, Jai-akson and Ozawa relate a conserved energy moment with symmetric energy assignment to flat bands \cite[Suppl.~Sec.~VIII]{iso}. These results concern the quadratic sector, not the exclusion of other three-site interactions and density assignments in Theorem~\ref{th:main}.

Aharonov and Eldar study three-qubit interactions that already commute term by term \cite[Theorem~1.1]{ae}. Brown and Poulin redistribute on-site terms into a commuting decomposition on triangle-free graphs under a positive quantum Markov hypothesis \cite[Theorem~4]{bp}. Here the premise is instead the vanishing of the total current. Once the commuting terms have been found, the exact support bound in Corollary~\ref{cor:support}, and its radius-one version in Theorem~\ref{th:dim}, are cases of the finite-range result of Lemm and Wessel \cite[Theorem~3]{lw}.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}